\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Castelnuovo bounds and the first wall for stable pairs}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Sharp Castelnuovo Bounds and the First Wall for Stable Pairs on Complete Intersection Calabi--Yau Threefolds},
  pdfkeywords={Castelnuovo bounds, stable pairs, Gopakumar--Vafa invariants, Calabi--Yau threefolds}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\OO}{\mathcal O}
\newcommand{\II}{\mathcal I}
\newcommand{\PP}{\mathbb P}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\eps}{\varepsilon}
\newcommand{\pa}{p_a}
\newcommand{\MM}{\mathcal M}
\newcommand{\cP}{\mathcal P}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\cExt}{\mathcal E xt}
\newcommand{\cHom}{\mathcal H om}
\newcommand{\RD}{\mathbf R\mathcal H om}
\allowdisplaybreaks[2]
\begin{document}
\title{Sharp Castelnuovo Bounds and the First Wall for Stable Pairs on Complete Intersection Calabi--Yau Threefolds}
\author{Yangcheng Li\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China\\
\small\href{mailto:liyc@m.scnu.edu.cn}{\texttt{liyc@m.scnu.edu.cn}}}
\date{}
\maketitle
\begin{abstract}
Let $X$ be a smooth complete intersection Calabi--Yau threefold of
degree $\kappa$ in projective space. Write $G(d)$ for Liu's conjectural
genus bound, including its periodic correction. We prove that $G(d)$
is the maximum arithmetic genus among degree-$d$ curves contained
in some hyperplane section of $X$, for every $d>0$. The same maximum
holds without the containment condition for $d\ge22\kappa$ and in
all degrees on the quintic. For $d\ge22\kappa$, or $d\ge20$ on the
quintic, the maximum among pure curves contained in no hyperplane
is exactly $G(d-1)$. At equality a unique hyperplane cuts out an
extremal curve of degree $d-1$ with residual a line.
In this degree range, for $0\le j<G(d)-G(d-1)$, the stable pair
scheme of Euler characteristic $1-G(d)+j$ is an \'etale locally
trivial projective space bundle over a moduli scheme of rank-one
sheaves on hyperplane sections. We characterize the possible
cohomology jump at the endpoint by a quotient onto the dualizing
sheaf of a line. The resulting formula for signed Gopakumar--Vafa
invariants is polynomial in $d$ at fixed residue and defect $j$.
Its leading coefficient gives eventual nonvanishing in twenty-five
residue classes, including all five on the quintic.
\end{abstract}


\section{Introduction}

Fix a smooth complete intersection Calabi--Yau threefold
$X\subset\PP^{c+3}_{\CC}$, with hyperplane class $H$.
What is the largest arithmetic genus of a pure curve of degree
$d$ that lies in no hyperplane section? The answer controls
a second question in curve counting. A stable pair supported
on a hyperplane section can be described by a section of a
rank-one sheaf on a surface. To use this description for the
whole moduli scheme one must recover the hyperplane in
infinitesimal families and control the cohomology of the surface
sheaf. We show that both requirements hold up to the precise
degree-dependent genus at which the first curves outside
hyperplanes occur.

\subsection{The two genus maxima}

Omitting linear equations, the five possible multidegrees are
listed in Table~\ref{tab:residues}. Write $\kappa=H^3$,
$h=h^0(X,\OO_X(1))=c+4$ and $d=\kappa k+r$ with $0\le r<\kappa$.
Define $h_r$ by the table and $h_{\kappa-r}=h_r$ for $r>0$.
Set
\begin{equation}\label{eq:notation}
 \eps(d)=h-h_r-\frac{r(\kappa-r)}{2\kappa},\qquad
 G(d)=1+\frac{d^2}{2\kappa}+\frac d2-\eps(d).
\end{equation}
This is the correction proposed in \cite[Conjecture~5.1]{Liu}.
For instance on a quintic $\eps(d)=2r(5-r)/5$. We also write
\begin{equation}\label{eq:AM}
 A(d)=G(d)-1,\qquad
 M(d)=h+A(d)-d=h_r+rk+\kappa\binom{k}{2}.
\end{equation}
The value $A(0)=0$ is a numerical convention.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}lrrll@{}}
\toprule
Type & $\kappa$ & $h$ & $h_0,\ldots,h_{\lfloor\kappa/2\rfloor}$
 & $G(1),\ldots,G(\lfloor\kappa/2\rfloor)$\\
\midrule
$(5)$ &5&5&$5,3,2$&$0,0$\\
$(2,4)$ &8&6&$6,4,3,3,4$&$0,0,1,3$\\
$(3,3)$ &9&6&$6,4,3,3,2$&$0,0,1,1$\\
$(2,2,3)$ &12&7&$7,5,4,4,3,3,4$&$0,0,1,1,2,4$\\
$(2,2,2,2)$ &16&8&$8,6,5,4,4,3,3,3,4$&$0,0,0,1,1,2,3,5$\\
\bottomrule
\end{tabular}
\caption{The periodic correction and the small degrees realizing it.}
\label{tab:residues}
\end{table}

By a curve we mean a one-dimensional closed subscheme. A curve is
\emph{pure} if its structure sheaf has no nonzero zero-dimensional
subsheaf. Neither connectedness nor reducedness is required.
Containment is scheme-theoretic. We say that a curve is
\emph{outside hyperplanes} if no member of $|H|$ contains it.
For a subscheme $Z$ of dimension at most one, $\deg_1 Z$ denotes
the coefficient of $t$ in its Hilbert polynomial. A hyperplane
section $S$ \emph{carries degree $b$ of $C$} if $\deg_1(C\cap S)=b$.
The maximum in (i) below is taken over the entire linear system.

\begin{theorem}\label{thm:geometry}
On every smooth $X$ of the five types the following hold.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item In every degree $d>0$ the maximum of $\pa(C)$ among curves
contained in a hyperplane section is $G(d)$.
\item Among all curves the maximum is $G(d)$ for $d\ge22\kappa$,
and in every positive degree on the quintic.
\item For $d\ge22\kappa$, or $d\ge20$ on the quintic, the maximum
among pure curves outside hyperplanes is $G(d-1)$. Every curve
attaining this second maximum has a unique hyperplane section
carrying degree $d-1$. Its intersection with that surface is pure
of genus $G(d-1)$ and its residual is a line.
\end{enumerate}
\end{theorem}

Purity in part (iii) is essential. Adding an isolated point off
the unique hyperplane of an extremal curve decreases its genus
by one and destroys containment. For pure curves the difference
between the two maxima grows linearly. More generally the
numerical cost of a residual degree $a$ is
\begin{align}
 T(d,a)&=A(d)-A(d-a)-A(a)-a \notag\\
 &=\frac{a(d-a-\kappa)}{\kappa}+\eps(d-a)+\eps(a)-\eps(d),
 \qquad 0<a<d. \label{eq:T}
\end{align}
Proposition~\ref{prop:attain} realizes this cost on every smooth
member for $d-2a>\kappa$ and proves optimality whenever the
degree-$a$ bound is known. Since $A(1)=-1$, the first cost is
\begin{equation}\label{eq:threshold}
 T(d):=T(d,1)=G(d)-G(d-1)=
 \begin{cases}k+2&r=0,\\ k+1+h_r-h_{r-1}&r>0.\end{cases}
\end{equation}
Thus $k-1\le T(d)\le k+2$. We will use $0\le\eps<4$ and
$\eps(u+v)\le\eps(u)+\eps(v)$, both read directly from
Table~\ref{tab:residues}. For the latter check one can restrict
to $1\le u\le v$ and $u+v\le\kappa$ by symmetry. Substituting
in \eqref{eq:notation} reduces the check to
$h_u+h_v\le h+h_{u+v}-uv/\kappa$, with $h_\kappa=h_0$.

\subsection{A sharp range for the stable pair scheme}

The \emph{first wall} in the title refers to the first value of
$j$ for which a stable pair of degree $d$ and Euler characteristic
$-A(d)+j$ can occur outside hyperplanes. This terminology concerns
the support of pairs as the integer $j$ varies. The stability condition stays fixed.

Let $\MM_{r,j}$ parametrize stable pure surface sheaves on $X$
of first Chern class $H$ which, on their supporting hyperplane
sections, have rank one, degree $r$ and Euler characteristic
$h_r-j$. Let $\Omega_{r,j}$ be the Behrend-weighted Euler
characteristic of this projective moduli scheme.
The base $\MM_{r,j}$ is independent of the twist $k$.

\begin{theorem}\label{thm:bundle}
Suppose $d\ge22\kappa$, or $d\ge20$ on the quintic. For every
integer $0\le j<T(d)$ the stable pair scheme admits a canonical
morphism
\[
 P_{-A(d)+j}(X,d)\longrightarrow \MM_{r,j}.
\]
It is an \'etale locally trivial projective space bundle with
fiber $\PP H^0(S,E(k))$ of dimension $M(d)-j-1$ over a sheaf
$E$ on $S$. At $j=T(d)$ stable pairs outside hyperplanes exist
on every $X$.
\end{theorem}

In particular the theorem identifies the full scheme even when
it has nilpotents. The construction gives a Brauer--Severi scheme without
requiring a universal sheaf on the coarse moduli scheme.
The endpoint also has an intrinsic description on the surface
side. A rank-one torsion-free sheaf $F$ of degree $d$ with
$\chi(F)=M(d)-T(d)$ has $h^1(F)\le1$. A jump occurs precisely
when $F$ has a quotient $\omega_L$ on a line, with extremal
kernel of degree $d-1$. Both the kernel and the line are unique
(Theorem~\ref{thm:vanishing}).

\begin{theorem}\label{thm:gv}
Suppose $d\ge22\kappa$, or $d\ge20$ on the quintic.
The Gopakumar--Vafa invariants vanish for $g>G(d)$, and for
every integer $0\le j<T(d)$ one has
\begin{equation}\label{eq:transform}
 (-1)^{M(d)+j-1}n_{G(d)-j,d}
 =\sum_{i=0}^j (M(d)-i)\Omega_{r,i}
       K_{j-i}(2A(d)+1-2j),
 \qquad K_l(N)=[x^l]\frac{1+x}{(1-x)^N}.
\end{equation}
For fixed $r,j$ the right hand side is a polynomial in $d$ of
degree at most $2j+2$, with
\begin{equation}\label{eq:leading}
 [d^{2j+2}]\big((-1)^{M(d)+j-1}n_{G(d)-j,d}\big)
       =\frac{\Omega_{r,0}}{2\kappa^{j+1}j!}.
\end{equation}
For $r=0,\pm1,\pm2$ this coefficient is nonzero on all five
types. In these residues the highest nonzero genus is $G(d)$,
and every fixed layer $G(d)-j$ is nonzero for all sufficiently
large $d$ in the residue.
\end{theorem}

Here a residue means a pair consisting of a multidegree and
a class modulo its degree $\kappa$. Theorem~\ref{thm:geometry}(i) covers all fifty
residues. For the virtual conclusion we compute the leading
degrees in the twenty-five residues specified in
Theorem~\ref{thm:gv}. These include every quintic residue.
For example, on the quintic the five consecutive widths are
$k+2,k-1,k,k+1,k+2$, and the five values of $\Omega_{r,0}$ are
$5,8625,-1218500,-1218500,8625$. The same transform applies in
the other residues without any nonvanishing assumption.

\subsection{Previous work and strategy}

Liu and Ruan \cite{LR} proved the uncorrected quintic bound,
its enumerative vanishing and the highest-genus formula in
degrees divisible by five. In fact \cite[Proposition~6.2]{LR}
already gives the projective bundle of extremal curves for
$d=5k$, $k\ge2$. In the common range this is the case $r=j=0$
of Theorem~\ref{thm:bundle}, since the pair is then surjective
and $\MM_{0,0}=|H|$. Liu \cite{Liu} proposed the
periodic correction and proved it through degrees $15,8,9,6,6$,
respectively. That paper also lists work in preparation by
Feyzbakhsh and Liu on sharp Castelnuovo bounds
\cite[reference~18]{Liu}. We do not use results from that project. Di Gennaro, Rapagnetta and Sabatino
\cite{DRS1} and \cite[Theorems~1.1 and~1.2]{DRS2} established large-degree estimates and the
uncorrected bound for complete intersection Calabi--Yau
threefolds, including the equality case. Li, Liu, Perry and Zhao
\cite{LLPZ} obtain a general bound up to a constant term.
Theorem~\ref{thm:geometry} addresses the residue correction,
attainment and the next support threshold. For the four
nonquintic types the unrestricted bound in the intervening
small degrees is left open here.

Feyzbakhsh's wall-crossing formulas in \cite[Appendix~A]{AFKPS}
express stable pair invariants near the Castelnuovo bound in terms
of rank-zero Donaldson--Thomas invariants. In particular,
\cite[Theorem~3, (A.14)--(A.15)]{AFKPS} gives the top quintic
formula for $5\mid d$ and a conditional formula in the other
residues in the degree range specified there. We explain after
Theorem~\ref{thm:surface} how its surface inequality implies the
vanishings in \cite[Appendix~A.3, Conjecture~1]{AFKPS}.
See also \cite{FT,CYCLOPS} and Sheshmani's calculation of the
primitive quintic polar part \cite{Sheshmani}. In subsequent work
Sheshmani \cite{SheshmaniIII} proves the period identity for a very
general quintic. The quintic surface coefficients are therefore
also accessible by a different method. We compute the leading ones
by flags of low-degree curves.

Our comparison concerns the full stable pair scheme, including
infinitesimal families, for every $j<T(d)$. At $j=T(d)$ we
construct pairs outside hyperplanes, so the construction via
supporting hyperplanes cannot cover the entire scheme. This
sharpness statement concerns the geometry. It does not assert
that a numerical identity must fail at the endpoint, where
weighted contributions could cancel. The computation of the
leading term in \eqref{eq:leading} uses no modularity assumption.

Two parallel arguments connect the genus problem with the
moduli problem. Sections~\ref{sec:surface} and~\ref{sec:seeds}
first determine the extremal Euler characteristics using
linear series on a smooth curve section and realize them by
linkage. Section~\ref{sec:three} constructs a rank-two extension
on the threefold from a section of a twisted dualizing sheaf.
Related uses of instability in speciality estimates appear in
\cite[Section~4]{DF}. Tracking the residual degree for a
torsion-free middle term allows us to treat arbitrary pure curves.
On the surface, failure of vanishing produces another rank-two
extension. Its rank-one factors are constrained by exactly the
same function $T(d,a)$ (Section~\ref{sec:vanishing}). Finally
Sections~\ref{sec:moduli} and~\ref{sec:numbers} recover the
support in families and compute the resulting invariants.

\paragraph{Relation to the longer manuscript.}
Parts of this paper appeared in the author's longer preprint
\cite{Long}. We give the proofs needed here independently of that
text. The present treatment emphasizes the two rank-two extension
arguments, the classification at the endpoint and the construction
by liaison addition on arbitrary smooth members.

\section{Extremal classes on hyperplane sections}\label{sec:surface}

\subsection{Normal surfaces and their divisors}
We write $E(t)=E\otimes\OO(tH)$, also after restriction. By the
Lefschetz theorem $\operatorname{Pic}(X)=\ZZ H$. In particular every
$S\in|H|$ is integral, since the classes of its prime components
are positive multiples of $H$.

\begin{lemma}\label{lem:normal}
Every $S\in|H|$ is a normal Gorenstein surface with
$K_S=H$, $H^2|_S=\kappa$ and $\chi(\OO_S)=h$.
\end{lemma}
\begin{proof}
Write $S=X\cap V(s)$ and let $(a_1,\ldots,a_c)$ be the defining
degrees. On $V(s)$ the differential of $s$ gives a nowhere zero
section of $\Omega_{\PP^{c+3}}(1)|_{V(s)}$. Its image in
$\Omega_X(1)|_S$ vanishes along the reduced singular locus of $S$.
If this locus contained an integral curve $T$, the conormal
sequence restricted to $T$ would therefore give a nowhere zero
section of $\bigoplus_i\OO_T(1-a_i)$. Exactness is preserved since
the quotient in the conormal sequence is locally free. The negative
degrees exclude such a section. Thus $S$ is regular in codimension
one. It is a Cartier divisor in a smooth variety, so it is
Gorenstein and normal by Serre's criterion. The formulas follow
from adjunction and the complete intersection resolution, which
also gives $H^1(\OO_S)=0$ and $h^0(\OO_S(1))=h-1$.
\end{proof}

A pure curve on $S$ is an effective Weil divisor. Indeed its ideal
has depth two at closed points by the depth lemma, and is locally
principal in codimension one. Conversely a divisorial ideal cuts
out a pure curve unless it is the unit ideal. We use $\OO_S(C)$
for the dual of $\II_{C/S}$ and interpret addition of divisors
using reflexive tensor products. A rank-one reflexive sheaf $E$
is maximal Cohen--Macaulay, so local and global duality give
\begin{equation}\label{eq:dual}
 \mathcal E xt_S^i(E,\omega_S)=0\quad(i>0),\qquad
 H^i(S,E)^*\simeq H^{2-i}(S,E^\vee(1)).
\end{equation}
We measure the degree of a torsion-free sheaf by the degree of
its restriction to a general smooth curve section. For a rank-one
sheaf of degree $e$ the polynomial is
\begin{equation}\label{eq:tw}
 \chi(E(t))=\chi(E)+et+\frac{\kappa}{2}t(t-1).
\end{equation}
This follows by taking differences along the curve section, of genus
$\kappa+1$. A rank-one torsion-free sheaf and its reflexive hull
have the same degree. A nonzero section of a reflexive sheaf of rank
one determines an effective Weil divisor of that degree.

For a pure curve $C\subset S$ of degree $d$, use
$\chi(\OO_C(t))=td+1-\pa(C)$ to get
\begin{equation}\label{eq:liaison}
 \chi(\II_{C/S}(m))=h+\frac{e(e-\kappa)}{2\kappa}
 -\delta(C),\qquad e=m\kappa-d,\qquad
 \delta(C)=1+\frac{d^2}{2\kappa}+\frac d2-\pa(C).
\end{equation}
Thus $\delta$ is invariant under translation by $H$. It is also
invariant under residual linkage $C+R\sim mH$ with $\deg R>0$,
since $\II_{C/S}(m)\simeq\OO_S(R)$ and
$\chi(\OO_S(R))=\chi(\II_{R/S}(1))$ by \eqref{eq:dual}.
These identities use no Cartier hypothesis on either curve.

\subsection{Linear series on the curve section}

The correction in the genus bound can be read off from small linear
series on a smooth curve section. We write $H$ for the restricted
hyperplane class and use additive notation for line bundles.

\begin{lemma}\label{lem:sectional}
Let $\Sigma\subset\PP^n$ be a smooth integral complete intersection
of the same multidegree as $X$, with $n=h-3$. Put
$a_r=1$ for $0<r<\kappa/2$ and $a_{\kappa/2}=2$ when $\kappa$ is even.
For $0<r\leq\kappa/2$, line bundles $L$ and $B$ on $\Sigma$ of
degrees $r$ and $\kappa-r$, respectively, satisfy
\[
 h^0(L)\leq a_r,\qquad h^0(B)\leq h_r-a_r.
\]
Every line bundle of degree $\kappa$ has fewer than $h$ sections.
\end{lemma}

\begin{proof}
We have $K_\Sigma=2H$, $g(\Sigma)=\kappa+1$ and
$s:=h^0(H)=n+1$. Let $P_j$ be the product of the $j$ largest
defining degrees, with $P_0=1$ and $P_j=0$ for $j<0$.
For $0\leq j\leq n-2$ a $j$-plane meets $\Sigma$ in length
at most $P_j$. Indeed the common zero scheme of the restricted
equations is finite since $\Sigma$ is integral and nondegenerate.
One may cut a zero-dimensional complete intersection containing it
by choosing $j$ equations of the indicated degrees. For equal degrees
take general linear combinations. In the mixed cases all but one
of the equations are quadrics. Their common zero locus in the
$j$-plane has dimension at most one, so for $j\geq1$ choose $j-1$
general quadrics from their span, then a general equation of the
larger degree in the ideal. B\'ezout gives the claim.

The following table gives lower bounds $\gamma$ and $\tau$ for
the degrees of line bundles having at least two and at least three
sections, respectively. The last column gives the bounds on
$h^0(B)$ in increasing order of $r$.
\[
\begin{array}{c|cc|l}
 \kappa & \gamma & \tau & h_r-a_r\quad(1\leq r\leq\lfloor\kappa/2\rfloor)\\ \hline
 5 &4&5& 2,1\\
 8 &4&7& 3,2,2,2\\
 9 &6&8& 3,2,2,1\\
 12&6&9& 4,3,3,2,2,2\\
 16&8&12&5,4,3,3,2,2,2,2
\end{array}
\]
To prove the first two bounds, consider a linear series of degree
less than $2s$ with at least $m$ sections, where $m=2$ or $3$.
Remove its base divisor and denote the resulting line bundle by
$T$, of degree $t$. A base point free pencil in $H^0(T)$ gives,
by the pencil trick and Riemann--Roch,
\[
 t+h^0(H-T)=h^0(H+T)\geq 2s-h^0(H-T).
\]
Thus $H-T$ is effective. The corresponding divisor has length
$\kappa-t$ and lies in the common zero locus of at least $m$
independent linear forms, since $h^0(T)\geq m$. It follows that
$t\geq\kappa-P_{n-m}$. For $m=2,3$ these lower bounds are precisely
$\gamma,\tau$, both at most $2s$. This proves them in all degrees
and already gives the assertion for $L$.

For $\kappa=12,16$ we also claim that a line bundle $T$ of degree
$t=10,13$, respectively, has at most three sections. Otherwise
$h^0(T)=4$ and $T$ is base point free, since a bundle of degree
$t-1$ has at most three sections by subtracting points down to
degree $\tau-1$. Moreover $h^0(H-T)=0$. Indeed, a divisor of
$H-T$ would have length $2$ or $3$ and would lie in a linear
space of dimension at most $n-4$, contradicting the bound $P_{n-4}$.

The map given by $T$ is birational onto its nondegenerate image
in $\PP^3$. This follows from primality for $t=13$. For $t=10$ the
only alternative is a double cover of a quintic space curve.
Its normalization has genus at most two by Castelnuovo's bound,
so pullback would give a pencil of degree at most four, contrary
to $\gamma=6$.

By the trisecant lemma a general plane cuts this image in distinct
smooth points with no three collinear. To recall the argument, a
two-dimensional family of collinear triples of distinct smooth
points would dominate the space of pairs with finite general fiber.
Locally over a general pair $x,y$, write the third point in
homogeneous lifts as $z=\lambda x+\mu y$. Differentiating with
respect to each point modulo $\langle x,y\rangle$ shows that the
two tangent directions there are proportional, since both lie in
the image of the tangent direction at $z$. Thus the two tangent
lines are coplanar. Projection from the tangent line at a general
$x$ then has zero differential at general $y$, hence is constant
in characteristic zero. This contradicts nondegeneracy. The
trisecants therefore vary in dimension at most one and a general
plane contains none.

Let $D\in |T|$ be such a plane section on $\Sigma$.
Since $h^0(H-T)=0$, we can choose $s$ points of $D$ imposing
independent conditions on $H$. Choose two more points $p,q$ of $D$.
The line through their images in the cutting plane gives a section
of $T$ vanishing at $p,q$ and nonzero at the first $s$ points.
Its products with the sections of $H$ have rank $s$ on these
points. Two further products separate the values at $p,q$.
Consequently restriction of $H+T$ to $D$ has rank at least $s+2$
and kernel of dimension $s$. This contradicts
$h^0(H+T)=t<2s+2$.

Finally a bound of $u$ sections in degree $v$ gives a bound of
$u+b$ in degree $v+b$ for $b\geq0$ by subtracting $b$ points.
Applying this to the bounds in degrees $\gamma-1,\tau-1$ and,
for the last two types, $10,13$ respectively, gives the last
column of the table. In degree $\kappa$ the resulting upper
bounds are $3,4,4,5,6$, all strictly less than $h$.
\end{proof}

\begin{theorem}\label{thm:surface}
Let $S$ be any hyperplane section of $X$ and $E$ a rank-one
torsion-free sheaf of degree $0\leq r<\kappa$ on $S$. Then
$\chi(E)\leq h_r$. Equality forces $E$ to be reflexive and
$H^1(S,E)=0$. At equality $E\simeq\OO_S$ if $r=0$, and for
$0<r\leq\kappa/2$ one has
\[
 h^0(E)=a_r,\qquad h^0(E^\vee(H))=h_r-a_r.
\]
For $r>\kappa/2$ the same description applies to $E^\vee(H)$
in degree $\kappa-r$ at equality.
Every one-dimensional closed subscheme $C\subset S$ of degree
$d>0$ satisfies $\pa(C)\leq G(d)$.
\end{theorem}

\begin{proof}
Passing to the reflexive hull increases $\chi$ by the length of
the quotient, so we may assume that $E$ is reflexive. Duality
permits replacing $E$ by $E^\vee(H)$ if $r>\kappa/2$. A general
hyperplane curve $\Sigma$ of $S$ is smooth and integral by Bertini
and avoids the finite singular locus. Thus both sheaves restrict
to line bundles. For $0<r\leq\kappa/2$ restriction on sections is
injective for both sheaves, as twisting either by $-H$ gives
negative degree. By Lemma~\ref{lem:sectional},
\[
 \chi(E)=h^0(E)+h^0(E^\vee(H))-h^1(E)
 \leq a_r+(h_r-a_r)=h_r.
\]
Equality gives all the stated cohomology assertions. In degree
zero a section of $E$ or $E^\vee$ forces $E\simeq\OO_S$, since an
effective Weil divisor of degree zero is zero. Otherwise
$h^0(E)=0$ and restriction is injective on sections of $E^\vee(H)$,
giving $\chi(E)<h$ by the last assertion of the lemma.
For $\OO_S$ the vanishing of $H^1$ follows from the complete
intersection resolution.

Removing any zero-dimensional torsion from $\OO_C$ increases
the genus by its length. For pure $C$ write $d=k\kappa+r$ and
take $E=\OO_S(C-kH)$. Duality and the Hilbert polynomial give
\[
 \chi(E)=\chi(\II_{C/S}(k+1))
 =h-\frac{r(\kappa-r)}{2\kappa}
   -\left(1+\frac{d^2}{2\kappa}+\frac d2-\pa(C)\right).
\]
The sheaf bound is therefore equivalent to $\pa(C)\leq G(d)$.
\end{proof}

\Needspace{8\baselineskip}
\begin{remark}[Quintic vanishing conditions]\label{rem:polar}
Consider a pure surface sheaf $i_*E$ on the quintic with
$\ch_1=H$ and $\ch_2=\pm(1/2+p/5)H^2$ for $p=1,2$.
Its support is a hyperplane section with generic multiplicity one,
so purity makes it a sheaf on that section, as explained in
Section~\ref{sec:moduli}. Comparing the linear coefficients in
Riemann--Roch and \eqref{eq:tw} gives
$\deg E=5/2+H\ch_2$, hence $\deg E=-p$ or $5+p$.
In the first case normalize by $E(1)$ and in the second by $E(-1)$.
In both cases Theorem~\ref{thm:surface} gives
\[
 \chi(E)\le h_p+p=4.
\]
On the other hand, if $\ch_3=(1/6-m/5)H^3$, then
$\chi(E)=5-m$ by Riemann--Roch, since $c_2(X)=10H^2$.
Thus the moduli spaces for $m=0$ when $p=1$ and $m=0,-1$
when $p=2$ are empty. This gives the vanishings of
\cite[Appendix~A.3, Conjecture~1]{AFKPS} directly.
\end{remark}

\begin{corollary}\label{cor:acm}
If $E$ is as in Theorem~\ref{thm:surface} and $\chi(E)=h_r$,
then $H^1(S,E(t))=0$ for every integer $t$.
\end{corollary}
\begin{proof}
The case $r=0$ is the complete intersection vanishing.
Let $r>0$ and $L=E|_\Sigma$. The bounds of Lemma~\ref{lem:sectional}
are attained by both restrictions at equality, so
$h^1(L(1))=h^0(H-L)=h^2(E)$. In the restriction sequence
for $E(1)$ the map $H^1(L(1))\to H^2(E)$ is surjective since
$H^2(E(1))=0$. It is therefore an isomorphism, and
$H^1(E(1))=0$ follows from $H^1(E)=0$.
For $t\ge2$ we have $H^1(L(t))=0$ by degree and may continue by
induction. Apply the same argument to $E^\vee(1)$ and use
\eqref{eq:dual} for negative twists.
\end{proof}

In particular the equality cases on $S$ have a uniform description.
They are pure, and their Weil divisor classes are
\[
 \begin{cases}
 kH & r=0,\\
 kH+R & 0<r\leq\kappa/2,\\
 (k+1)H-R & \kappa/2<r<\kappa,
 \end{cases}
\]
where $R$ has degree $u=\min(r,\kappa-r)>0$ and genus $G(u)$
in the last two cases. Indeed the sections just obtained give
$R$, and $\chi(\OO_S(R))=h-1-u+\pa(R)=h_u$. Conversely translation
and residual linkage show that every effective divisor of these
classes is extremal. The choices of $R$ in its class form a point
unless $2u=\kappa$, when they form a pencil. Since $S$ is linearly
normal, $h^0(\II_{R/S}(1))=h_u-a_u$ gives
$\dim\langle R\rangle=h-2-h_u+a_u$. In particular $u=1,2$
give a line and a plane conic, respectively, with reducible and
double conics allowed.

\section{Realizing every residue on every smooth member}\label{sec:seeds}

There are two issues in passing from the surface inequality to
sharpness. One needs curves in every residue, and they must
remain pure when the threefold specializes. The equality statement
of Theorem~\ref{thm:surface} addresses the second issue.

\begin{theorem}\label{thm:seeds}
For every $d>0$ there is a pure curve of degree $d$ and genus
$G(d)$ on a hyperplane section of $X$. For each $d$ the
supporting hyperplane can be chosen outside any prescribed
finite set of hyperplanes.
\end{theorem}

\begin{proof}
First consider degrees $1\le u\le\lfloor\kappa/2\rfloor$.
For each of the twenty cases in Proposition~\ref{prop:certificate}
of Appendix~\ref{app:certificate}, a general threefold has a
smooth curve of degree $u$ and genus $G(u)$ in a linear space
of codimension at least two. To specialize, take the relative
Hilbert scheme of polynomial $ut+1-G(u)$ over the open parameter
space of smooth complete intersections, together with the
Grassmannian of linear spaces of the indicated dimension. The
closed incidence of containment is proper over the parameter
space. Its image contains a dense open set and hence is the whole
base. Any limit is contained in a hyperplane. Removing nonzero
zero-dimensional torsion from its structure sheaf would raise
the genus above $G(u)$, contradicting Theorem~\ref{thm:surface}.
This proves the required assertion for these twenty cases
without assuming smoothness of the limiting curves.

\paragraph{The remaining four cases.}
For types $(2,2,3)$ and $(2,2,2,2)$ we need the two degrees
$\kappa/2$ and $\kappa/2-1$. Fix a line $L\subset X$ as supplied
above. For $(2,2,3)$ the pencil of quadrics in seven variables
meets the determinant hypersurface. For $(2,2,2,2)$ the projective
three-space of quadrics in eight variables meets the locus of
corank at least two, which has codimension three. The latter
codimension follows by choosing a two-dimensional kernel and a
nondegenerate form on the quotient. Thus in both cases one of
the defining quadrics, after a change of basis, has rank at most
six. On that quadric extend $L$ to an isotropic linear space $P$
of projective dimension three or four, respectively. This is
possible by passing to the quotient by the radical, extending
the image to a maximal isotropic subspace and taking its inverse
image. If the inverse image has larger dimension, choose a
subspace of the required dimension in it containing $L$.

There is no surface in $X\cap P$. Such a surface would be a
component of each hyperplane section through $P$, whereas two
distinct hyperplanes cut integral distinct surfaces by
Lemma~\ref{lem:normal} and linear normality. The remaining
equations therefore cut a complete intersection curve $Y$ of
type $(2,3)$ in $\PP^3$ or $(2,2,2)$ in $\PP^4$. In both cases
$\omega_Y=\OO_Y(1)$ and $\deg Y=\kappa/2$, giving
$\pa(Y)=4$ or $5$, respectively.

The residual to $L$ in $Y$ is defined by the ideal
$\cHom_Y(\OO_L,\OO_Y)$ in $\OO_Y$. This ideal is
$\omega_L(-1)=\OO_L(-3)$ by duality. The residual is pure,
since its structure sheaf is the image of the multiplication
map $\OO_Y\to\cHom_Y(\II_{L/Y},\OO_Y)$, a subsheaf of a pure
sheaf. Its degree is $\kappa/2-1$ and its genus is $\pa(Y)-2$.
These are the two required curves in each type.

\paragraph{Translation and linkage.}
All the curves of degree $u$ just constructed lie in linear
spaces of codimension at least two. Choose a hyperplane $S$
through such a space and a second one through the same space.
Their intersection on $X$ is a Cartier divisor on $S$ containing
the curve. Subtraction as a Weil divisor gives a pure residual
curve of degree $\kappa-u$ with the same $\delta$ by
\eqref{eq:liaison}. This realizes the complementary residue.
Adding an effective divisor of class $kH$ on $S$ preserves
$\delta$ and realizes degree $k\kappa+r$ for every nonzero
residue $r$. Multiples of $\kappa$ are realized by $kH$ itself.
In each construction $S$ varies in a linear system of positive
dimension, proving the last assertion.
\end{proof}

In particular $h_r$ is the exact maximum of $\chi(E)$ over all
hyperplane sections of a fixed $X$ and all rank-one torsion-free
sheaves of normalized degree $r$ on them. For $r>0$ take
$E=\OO_S(R)$ with $R$ the curve constructed in degree $r$.
For $r=0$ take $E=\OO_S$. The assertion concerns a maximum over
the linear system. The divisor classes available on a particular
surface can be much more restricted.

\section{The first genus outside a hyperplane}\label{sec:three}

We next pass from an extremal problem on surfaces to one on $X$.
The key point is that a section of the dualizing sheaf of a curve
gives a rank-two sheaf on $X$ even if the section fails to generate
at some generic points. Keeping the degree of the residual scheme
in the instability calculation will distinguish the first possible
failure of hyperplane containment.

\subsection{Extracting a divisor by instability}

Let $D\in |tH|$ have equation $s$. For a pure curve $C$ let $R$
be defined by $\II_{C/X}:s$. Multiplication by $s$ gives
\begin{equation}\label{eq:res}
 0\longrightarrow\OO_R(-t)\xrightarrow{\ s\ }\OO_C
 \longrightarrow\OO_{C\cap D}\longrightarrow0.
\end{equation}
Thus $R$ is empty or pure. If $a=\deg R$, the one-dimensional
degree of $C\cap D$ is $b=d-a$. When $a,b>0$ we have
\begin{equation}\label{eq:resgen}
 \pa(C)-1=(\pa(C\cap D)-1)+(\pa(R)-1)+ta .
\end{equation}
We omit the residual term and the correction when $a=0$.
A zero-dimensional subsheaf of $\OO_{C\cap D}$ contributes with
negative sign to the right hand side.

\begin{lemma}\label{lem:extract}
Let $m>2\sqrt{d/\kappa}$ be an integer. If
$H^0(C,\omega_C(-m))\ne0$, there exist an integer $1\le t<m/2$
and a divisor $D\in|tH|$ such that
\begin{equation}\label{eq:degreecost}
 \deg R\le d-\kappa t(m-t).
\end{equation}
\end{lemma}
\begin{proof}
Since $X$ is arithmetically Cohen--Macaulay, duality gives
\[
 \Ext^1_X(\II_{C/X}(m),\OO_X)
 \simeq\Ext^2_X(\OO_C(m),\OO_X)
 \simeq H^0(C,\omega_C(-m)).
\]
Here $C$ is Cohen--Macaulay of codimension two and $\omega_X=\OO_X$.
Choose a nonsplit extension
\[
 0\longrightarrow\OO_X\longrightarrow U
 \longrightarrow\II_{C/X}(m)\longrightarrow0 .
\]
The sheaf $U$ is torsion-free and
$(4c_2(U)-c_1(U)^2)H=4d-\kappa m^2<0$. By the classical
Bogomolov inequality for slope-semistable sheaves
\cite[Chapter~7]{HL}, its saturated destabilizing subsheaf has
rank one. Taking double duals of the rank-one factors and using
$\operatorname{Pic}(X)=\ZZ H$ gives an exact sequence
\[
 0\longrightarrow\II_Z(m-t)\longrightarrow U
 \longrightarrow\II_W(t)\longrightarrow0,\qquad t<m/2,
\]
where $Z,W$ have codimension at least two and may be empty.
A map from $\II_Z(m-t)$ to $\OO_X$ is zero since $m-t>0$.
Consequently the composite with $\II_{C/X}(m)$ is nonzero, and
so is the map $\OO_X\to\II_W(t)$ from the original extension.
It follows that $t\ge0$. If $t=0$, a nonzero constant lies in
$\II_W$, giving a retraction of the original inclusion. Hence $t>0$.

The composite $\II_Z(m-t)\to\II_{C/X}(m)$ is multiplication by
a section $s$ of $\OO_X(t)$, as is seen by taking double duals.
Thus $\II_Z\subseteq\II_{C/X}:s$. With $\deg_1$ denoting
one-dimensional degree, the second Chern class gives
\[
 \deg R\le\deg_1 Z,\qquad
 d=\deg_1 Z+\deg_1 W+\kappa t(m-t).
\]
This proves the lemma.
\end{proof}

\Needspace{8\baselineskip}
\begin{lemma}\label{lem:coarse}
In every positive degree, $\pa(C)-1\le U(d):=d^2/(2\kappa)+3d$.
\end{lemma}
\begin{proof}
After removing zero-dimensional torsion we induct on $d$.
Suppose $\pa(C)-1>U(d)$ and put
$m=\lfloor d/(2\kappa)\rfloor+3$. Then
\[
 m>d/(2\kappa)+2\ge 2\sqrt{d/\kappa},\qquad
 \chi(\omega_C(-m))=\pa(C)-1-md>0.
\]
In Lemma~\ref{lem:extract}, $t\ge2$ would give
$\kappa t(m-t)\ge2\kappa(m-2)>d$. Hence $t=1$.
The intersection has positive degree $b$ and the residual
has degree $0\le a<d$. Theorem~\ref{thm:surface} and induction give
\[
 \pa(C)-1\le\frac{b^2}{2\kappa}+\frac b2+U(a)+a
 = U(d)-\frac{5b}{2}-\frac{a(b-\kappa)}{\kappa}<U(d),
\]
since $b\ge\kappa(m-1)$. The proof includes the initial case
by using $U(0)=0$ for the empty residual.
\end{proof}

\subsection{Curves on integral quadric sections}

The divisor extracted with a smaller twist may have class $2H$.
An integral member of this system need not be normal. The following
estimate only uses that it is Gorenstein.

\begin{lemma}\label{lem:double}
If $D\in|2H|$ is integral and $Y\subset D$ is a curve of degree
$b>0$, then
\[
 \pa(Y)-1\le \frac{b^2}{4\kappa}+b+7\kappa+4.
\]
\end{lemma}
\begin{proof}
Purify $Y$ and put $m=\lceil b/(2\kappa)\rceil$,
$F=\II_{Y/D}(m)$ and $r=2\kappa m-b$. The sheaf $F$ is maximal
Cohen--Macaulay of rank one. Since $\omega_D=\OO_D(2)$, we have
\[
 \chi(\OO_D(m))=\chi(\OO_D)+\kappa m(m-2),\qquad
 \chi(F)=\chi(\OO_D)+\frac{r^2}{4\kappa}-r+
 \pa(Y)-1-\frac{b^2}{4\kappa}-b .
\]
For a maximal Cohen--Macaulay sheaf $V$ of rank one on $D$,
let $e$ be its degree on a general integral curve section $\Gamma$.
The sectional degree and genus are $2\kappa$ and $1+3\kappa$.
Taking differences gives
$\chi(V(l))=\chi(V)+el+\kappa l(l-2)$. Thus $F$ has degree $r$,
and $F^\vee(2)$ has degree $4\kappa-r$ by duality. The latter
sheaf is also maximal Cohen--Macaulay. These facts hold on the
possibly nonnormal surface by local duality.

The restriction $V|_\Gamma$ is torsion-free of rank one by depth.
A torsion-free rank-one sheaf of degree $e$ on an integral curve
has at most $\max(0,e+1)$ sections, by the injection given by
a nonzero section and the length of its cokernel.
Taking successive restrictions and stopping at negative twists
gives
\[
 h^0(V)\le\sum_{l\ge0}\max(0,e-2\kappa l+1).
\]
Since $0\le r<2\kappa$, we obtain
$\chi(F)\le h^0(F)+h^0(F^\vee(2))\le (r+1)+(6\kappa-2r+3)$.
Finally $\chi(\OO_D)=\chi(\OO_X(2))>0$ and
$r-r^2/(4\kappa)\le\kappa$, giving the result.
\end{proof}

\subsection{The sharp upper bound}

\begin{proposition}\label{prop:geowall}
For $d\ge22\kappa$, a pure curve $C$ of degree $d$ with
$\pa(C)\ge G(d-1)$ either lies in a hyperplane or satisfies
$\pa(C)=G(d-1)$ and fits into
\begin{equation}\label{eq:firstres}
 0\longrightarrow\OO_L(-1)\longrightarrow\OO_C
 \longrightarrow\OO_{C_0}\longrightarrow0 .
\end{equation}
Here $L$ is a line and $C_0=C\cap S$ is a pure extremal curve
of degree $d-1$ on a unique hyperplane section $S$ carrying that
much of $C$.
\end{proposition}
\begin{proof}
Set $m=\lfloor d/(2\kappa)\rfloor\ge11$. Then
$m^2>8(m+1)>4d/\kappa$. Since $0\le\eps<4$,
\[
 \chi(\omega_C(-m))\ge A(d-1)-md
 \ge \left(\frac12-\frac1\kappa\right)d-\frac12-4>0 .
\]
Lemma~\ref{lem:extract} gives $t\le2$, for
$3\kappa(m-3)\ge2\kappa(m+1)>d$. When $t=1$ a hyperplane carries
degree at least $\kappa(m-1)>d/2-2\kappa$. For $t=2$ the
residual has degree $a<6\kappa$. If $D$ splits into hyperplanes,
possibly coincident, one of them carries degree greater than
$d/2-3\kappa$. Indeed the degree cut out by a product is at most
the sum of the degrees cut out by its factors. This follows at
each generic point by filtering the quotient by the product in
the local Artin ring.

If $t=2$ and $D$ is integral, then $b=d-a>16\kappa$.
Lemmas~\ref{lem:coarse} and~\ref{lem:double} give
\[
 \pa(C)-1\le\frac{b^2}{4\kappa}+b+7\kappa+4+
              \frac{a^2}{2\kappa}+5a .
\]
Subtracting the right hand side from $A(d-1)$ gives at least
\[
 b\left(\frac b{4\kappa}-\frac12-\frac1\kappa\right)
 +a\left(\frac b\kappa-\frac92-\frac1\kappa\right)
 -7\kappa-\frac{17}{2}>0 ,
\]
a contradiction. Hence a hyperplane $S$ carries degree
$b>d/2-3\kappa$. Redefine $a=d-b$, now relative to $S$.
If $a=0$, purity gives $C\subset S$. If $a\ge2$,
\eqref{eq:resgen} yields
\begin{equation}\label{eq:gapcost}
 A(d)-(\pa(C)-1)\ge
 \frac{a(d-a-\tfrac72\kappa)}{\kappa}-\eps(d)>T(d).
\end{equation}
For the last inequality the quadratic is concave on
$[2,d/2+3\kappa]$. At the left endpoint its value before
subtracting $\eps(d)$ is $2d/\kappa-7-4/\kappa$.
At the right endpoint it is
$(d/2+3\kappa)(d/(2\kappa)-13/2)$.
Both exceed $d/\kappa+6$ for $d\ge22\kappa$, whereas
$T(d)\le d/\kappa+2$. This excludes $a\ge2$.

A pure degree-one residual is a line. By \eqref{eq:resgen},
$\pa(C)=\pa(C\cap S)\le G(d-1)$, and equality implies purity
of the intersection. For distinct $S_1,S_2\in |H|$ we have
\begin{equation}\label{eq:two}
 \deg_1(C\cap S_1)+\deg_1(C\cap S_2)\le d+\kappa
\end{equation}
by the union sequence and $\deg(S_1\cap S_2)=\kappa$.
This proves uniqueness and \eqref{eq:firstres}.
\end{proof}

\begin{proposition}\label{prop:quintic}
For $\kappa=5$ one has $\pa(C)\le G(d)$ in every degree.
Proposition~\ref{prop:geowall} holds already for $d\ge20$.
\end{proposition}
\begin{proof}
For $d\le15$ use \cite[Theorem~5.2(a)]{Liu}. Its exclusion of
planes and quadric surfaces follows from $\operatorname{Pic}(X)=\ZZ H$.
For $d\ge16$ it remains by Theorem~\ref{thm:surface} to treat
pure curves outside hyperplanes, since we can purify before testing containment. By \cite[Proposition~4.13]{LR},
\[
 \pa(C)\le 1+\frac{d^2}{10}+\frac d2-\frac{d-6}{5}.
\]
At $d=16,17$ its floors are $32,36$, respectively, and for
$d\ge18$ the saving is at least $12/5\ge\eps(d)$. This proves
the first assertion and forces hyperplane containment at equality
for $d\ge19$.

For the second assertion we use the two alternatives in
\cite[Corollary~3.3 and proof of Proposition~4.13, Cases 1 and 3]{LR}.
For a pure non-hyperplane curve of degree $d\ge20$ one has either
$\pa(C)\le d^2/15+2d/3+1$, or a hyperplane residual sequence
\eqref{eq:res} with $a\ge1$ and $b>\sqrt{10d}-5/2$.
Indeed in the non-neutral case the wall has index one, and
the factor $\OO_X(-1)$ is excluded by noncontainment. The
subscheme supplied by their Corollary~3.3 is contained in
$C\cap S$, so the actual intersection has at least its degree.
In the first case the difference between $G(d-1)$ and the
stated upper bound is at least
\[
 \frac{d^2-11d-84}{30}>0\qquad(d\ge20),
\]
using $\eps(d-1)\le12/5$.
In the second case $b\ge12$. The all-degree result and subadditivity of $\eps$ give
\[
 G(d)-\pa(C)\ge T(d,a)\ge a(b-5)/5 .
\]
For $a=2$, $T(d,2)-T(d)=T(d-1)-1>0$.
For $a\ge3$,
$a(b-5)-(d+10)=(a-1)(b-6)-16>0$, since $b\ge17$ if $a=3$.
As $T(d)\le(d+10)/5$, only $a=1$ remains. The preceding
equality argument then applies.
\end{proof}

\subsection{Attainment by liaison addition}\label{sec:addition}

The following construction works even when both supporting surfaces
are singular or the residual curve has a component in the first
surface. It is an application of liaison addition
\cite[Definition~2.1]{HMN}.

\begin{proposition}\label{prop:attain}
Let $a\ge1$ and $b>a+\kappa$. On every smooth $X$ there is a
pure curve $C$ of degree $d=a+b$ for which
\begin{equation}\label{eq:twoexact}
 \max_{S\in|H|}\deg_1(C\cap S)=b,\qquad
 \pa(C)=G(b)+G(a)+a-1.
\end{equation}
The displayed genus is maximal under the intersection condition
whenever the genus bound $G(a)$ holds for all degree-$a$ curves
on $X$. In particular this applies to $a=1$, to $a\ge22\kappa$
and to every $a$ on the quintic.
\end{proposition}
\begin{proof}
By Theorem~\ref{thm:seeds} choose distinct hyperplanes
$S=(s=0)$ and $S'=(f=0)$ carrying extremal curves $Y,R$ of
degrees $b-\kappa,a$, respectively. Define the ideal on $X$
\[
 \II_C=s\II_R+f\II_Y ,
\]
where multiplication includes the twist by $-H$.
Since $s,f$ form a regular sequence and $f\in\II_R$,
$\II_C:s=\II_R$. Indeed, if $s x=s u+f v$ with $u\in\II_R$
and $v\in\II_Y$, reduction modulo $s$ gives $v=s w$ and
$x=u+fw\in\II_R$. On $S$ the ideal of $C\cap S$ is
$f\II_{Y/S}$, defining the effective Weil divisor $Y+(S'|_S)$.
By \eqref{eq:liaison} this curve is pure of degree $b$ and genus
$G(b)$. Sequence~\eqref{eq:res} proves purity of $C$ and gives
the asserted genus. Every other hyperplane carries degree at most
$a+\kappa<b$ by \eqref{eq:two}. The upper bound follows from
\eqref{eq:resgen} and Theorem~\ref{thm:surface}, applied to a
hyperplane giving the maximum.
\end{proof}

Taking $a=1$ proves sharpness of Proposition~\ref{prop:geowall}.
Together with Theorems~\ref{thm:surface} and~\ref{thm:seeds} and
Proposition~\ref{prop:quintic}, this proves Theorem~\ref{thm:geometry}.
In particular the construction gives the first curve outside a
hyperplane in every residue on every smooth member. For $a,d-a$
both growing, \eqref{eq:twoexact} also gives limiting differences
$(G(d)-\pa(C))/d^2\to\alpha(1-\alpha)/\kappa$ for any
$a/d\to\alpha\in(0,1/2)$, independently of the two residues.

\section{Vanishing up to the first wall and the first cohomology jump}\label{sec:vanishing}

Let $S$ be any hyperplane section of $X$. For a rank-one torsion-free
sheaf $F$ on $S$ of positive degree $d=\kappa k+r$, write
\[
 j=M(d)-\chi(F),\qquad 0\le r<\kappa.
\]
Thus $E=F(-k)$ has degree $r$ and $\chi(E)=h_r-j$. By
Theorem~\ref{thm:surface} applied to $E^{**}$, we have $j\ge0$.
We call $F$ extremal if $j=0$. Every extremal sheaf is reflexive,
since the length of $F^{**}/F$ is at most $j$.

\begin{theorem}\label{thm:vanishing}
Suppose $k\ge4$. Then $H^2(S,F)=0$, and
\[
 H^1(S,F)=0\qquad\text{if }j<T(d).
\]
If $j=T(d)$, then $h^1(S,F)\le1$. Equality holds precisely when
there is an exact sequence
\begin{equation}\label{eq:jump-extension}
 0\longrightarrow B\longrightarrow F\longrightarrow
 \omega_R\longrightarrow0
\end{equation}
for a line $R\subset S$ and an extremal rank-one torsion-free sheaf
$B$ of degree $d-1$ on $S$. In that case both $B\subset F$ and $R$
are uniquely determined by $F$.
\end{theorem}

\begin{proof}
The assertion about $H^2$ follows from Serre duality, since
$\omega_S=\OO_S(H)$ and $d>\kappa$. Suppose $j\le T(d)$ and $H^1(S,F)\ne0$.
By Serre duality, a nonzero functional on this cohomology group gives
a nonsplit extension
\begin{equation}\label{eq:rank-two-extension}
 0\longrightarrow\omega_S\longrightarrow U\longrightarrow F
 \longrightarrow0.
\end{equation}
The middle term is torsion-free of rank two.

\paragraph{A rank-one subsheaf of large degree.}
Put $t=\lfloor k/2\rfloor$. The residue table gives
$T(d)=k+2$ for $r=0$ and $T(d)=k+1+h_r-h_{r-1}$ otherwise.
In particular $T(d)\le k+2$. The Hilbert polynomials give
\[
 \chi(U(-t))=h+h_r-j+
 \kappa\left(\binom{t}{2}+\binom{k-t}{2}\right)+r(k-t)>0,
\]
where the inequality follows from $k\ge4$ and $j\le k+2$.
If $H^0(U(-t))\ne0$, saturate the image of a nonzero map
$\OO_S(tH)\to U$ to obtain $B\subset U$ of degree at least
$\kappa t$. Otherwise $H^2(U(-t))\ne0$, so there is a nonzero
map $U\to\OO_S((t+1)H)$. Its kernel $B$ is saturated and has
degree at least $d+\kappa-\kappa(t+1)=d-\kappa t\ge\kappa t$.
In either case $Q=U/B$ is torsion-free of rank one.

Since $\deg B>\kappa$, the composite $B\to U\to F$ is nonzero,
hence injective. The induced map $\omega_S\to Q$ is then also
injective. Write
\[
 a=d-\deg B=\deg Q-\kappa,\qquad 0\le a\le d-\kappa t.
\]
If $a=0$, the cokernel of $\omega_S\to Q$ has finite length.
Every extension of a finite-length sheaf by $\omega_S$ splits
by local duality in dimension two. Torsion-freeness forces
$Q=\omega_S$, so $U\to Q$ would split
\eqref{eq:rank-two-extension}. Thus $a\ge1$.

\paragraph{The numerical cost of the quotient.}
The surface bound gives $\chi(B)\le M(d-a)$ and
$\chi(Q(-1))\le M(a)$. In particular
$\chi(Q)\le M(a)+a=h+A(a)$. Comparing the two expressions for
$\chi(U)$ yields
\begin{align}
 j &\ge A(d)-A(d-a)-A(a)-a \notag\\
   &=\frac{a(d-\kappa-a)}{\kappa}
       -\eps(d)+\eps(d-a)+\eps(a)=T(d,a).
 \label{eq:cohomology-cost}
\end{align}
If $a=2$, then $T(d,2)-T(d)=T(d-1)-1>0$ since
$A(2)=-1$ and $d\ge4\kappa$. For $a\ge3$, subadditivity of
$\eps$ gives $T(d,a)\ge a(d-\kappa-a)/\kappa$. Its minimum on
$[3,d-2\kappa]$ is at an endpoint, where the values are
$3(d-\kappa-3)/\kappa$ and $d-2\kappa$. Both exceed $k+2$ for
$k\ge4$ and $\kappa\ge5$. Thus $a=1$. As $A(1)=-1$, we get
$j\ge T(d,1)=T(d)$. This proves the strict vanishing assertion.

\paragraph{The equality case.}
Now let $j=T(d)$. If $H^1(S,F)\ne0$, equality holds in
both surface bounds above. Hence $B$ is extremal of degree $d-1$
and $Q(-1)$ is extremal of degree one. Both are reflexive.
The section $\OO_S\to Q(-1)$ exhibits $Q(-1)$ as
$\OO_S(R)$ for an effective Weil divisor of degree one, hence a line
$R$. This also applies when $R$ is not Cartier. Dualizing
$0\to\II_{R/S}\to\OO_S\to\OO_R\to0$ into $\omega_S$ gives
\[
 0\longrightarrow\omega_S\longrightarrow
 Q=\mathcal Hom_S(\II_{R/S},\omega_S)
 \longrightarrow\omega_R\longrightarrow0,
\]
with the first map induced by the section above. Quotienting
$0\to B\to U\to Q\to0$ by $\omega_S$ gives
\eqref{eq:jump-extension}.

By Corollary~\ref{cor:acm} applied to the normalized twist of
$B$ and by $d-1>\kappa$, we have
$H^1(S,B)=H^2(S,B)=0$. Consequently every sequence
\eqref{eq:jump-extension} with the prescribed $B$ and $R$ gives
$H^1(S,F)\simeq H^1(R,\omega_R)\simeq\CC$. This proves both the
converse and the dimension bound.

To prove uniqueness, start with any sequence
\eqref{eq:jump-extension} and pull back
$Q\to\omega_R$ along $F\to\omega_R$. The resulting extension of
$F$ by $\omega_S$ is nonsplit. Indeed the connecting map
$H^1(R,\omega_R)\to H^2(S,\omega_S)$ is an isomorphism by
duality with restriction of constants, and $H^1(S,F)\to
H^1(R,\omega_R)$ is an isomorphism as well. Since
$\operatorname{Ext}^1_S(F,\omega_S)$ is one-dimensional, all such
pullbacks are isomorphic over $F$, allowing a scalar on $\omega_S$.
Inside this common $U$ the saturated subsheaf $B$ is unique.
Any other such subsheaf has degree $d-1>\deg Q=\kappa+1$, so maps
to zero in $Q$ and lies in $B$. Saturation forces equality.
Its image in $F$ is therefore intrinsic, as is the support $R$ of
the quotient.
\end{proof}

\Needspace{9\baselineskip}
\begin{example}\label{ex:first-jump}
For $d=\kappa k+1$ with $k\ge4$, the equality case occurs on every smooth $X$
of the five types. Choose a line $R\subset X$ by
Theorem~\ref{thm:seeds} and a general hyperplane section $S$
containing it. This surface is smooth by Bertini away from $R$.
At a fixed point of $R$, containing the projective tangent space of
$X$ imposes two further linear conditions on hyperplanes through
$R$, so a general member is smooth along the line as well.
Take a general $w\in H^0(S,\OO_S((k-1)H))$ and let
$Z=R\cap V(w)$. If $\ell$ cuts out $R$ on $S$, the Koszul sequence
of $(w,\ell)$ gives
\[
 0\longrightarrow\omega_S
 \xrightarrow{(w,\ell)}\OO_S(kH)\oplus\omega_S(R)
 \longrightarrow F=\II_{Z/S}(kH+R)\longrightarrow0.
\]
Projection to the second summand modulo $\omega_S$ gives
\eqref{eq:jump-extension} with $B=\OO_S(kH)$, which is extremal.
Thus $j=T(d)=k-1$ and $h^1(S,F)=1$. The length of $Z$ is $k-1$.
\end{example}

\section{Stable pairs before the first wall}\label{sec:moduli}

Let $\MM_{r,j}$ be the moduli scheme of Gieseker stable pure
two-dimensional sheaves on $X$ with first Chern class $H$ and
Hilbert polynomial
\begin{equation}\label{eq:poly}
 h_r-j+rt+\frac{\kappa}{2}t(t-1).
\end{equation}
Every pure sheaf with these data has integral support cycle of
multiplicity one, since $H$ generates the Picard group. The
equation of this support acts by zero at the generic point, so
its image vanishes by purity. The sheaf is therefore the
pushforward of a rank-one torsion-free sheaf on a hyperplane
section. A proper subsheaf of the same dimension has a nonzero
quotient of smaller dimension and hence strictly smaller reduced
Hilbert polynomial. Thus semistability coincides with stability
and the moduli scheme is projective \cite[Chapter~4]{HL}.
By Theorem~\ref{thm:surface} it is empty for $j<0$.

A stable pair on $X$ is a map $s:\OO_X\to F$ with $F$ pure of
dimension one and cokernel of finite length \cite{PT}. If the
image is $\OO_C$, then $C$ is pure and
\begin{equation}\label{eq:image}
 \pa(C)=1-\chi(F)+\operatorname{length}(\operatorname{coker}s).
\end{equation}
The scheme of such pairs of degree $d$ and Euler characteristic $n$
is denoted by $P_n(X,d)$.

\subsection{Recovering the surface of a sheaf}

\begin{lemma}\label{lem:sheafbase}
A flat family of the surface sheaves above on $X\times B$ is
annihilated by a unique relative hyperplane, functorially in
the locally noetherian base $B$.
\end{lemma}
\begin{proof}
First work over local Artin rings with geometric closed point.
For the closed fiber $i_*E$ on $i:S\hookrightarrow X$ one has
$\cHom_S(E,E)=\OO_S$. Indeed an endomorphism is multiplication
by a rational function regular in codimension one, and $S$ is
normal. Consequently
\[
 \Hom_X(i_*E,i_*E(1))=H^0(S,\OO_S(1)).
\]
Restriction of linear forms onto this space is surjective with
kernel the equation of $S$, since $H^1(\OO_X)=0$.
In a small extension with kernel $I$ killed by the maximal ideal,
lift an annihilating equation arbitrarily. Its action on the
deformation reduces to zero, so flatness identifies the error
with a homomorphism $i_*E\to i_*E(1)\otimes I$ on the closed
fiber. Subtracting a linear form with coefficients in $I$
kills that error. Two corrections differ by an $I$-multiple of
the original equation and thus give the same line. This proves
the assertion over Artin rings by induction.

For a family $\mathcal E$ consider the incidence in $B\times|H|$
of linear forms whose multiplication map on $\mathcal E$ is
zero. It is closed. Locally on $B$ one can twist the source and
target by a common sufficiently positive power of $H$ so that
both direct images are locally free and commute with arbitrary
base change, and the source is relatively generated. The condition
is then the vanishing of the induced map of bundles, using the
tautological line on $|H|$. The incidence is proper and quasi-finite
over $B$, hence finite. The Artin argument gives an isomorphism
on completed local rings at closed points for families over
schemes of finite type over $\CC$. Thus the incidence is the
base itself by faithful flatness of completion. In general the same
argument works at each geometric point after strict henselization
and completion, or by pullback from a finite type parameter scheme
for framed sheaves. This constructs the desired relative hyperplane.
It is a flat relative Cartier divisor since the equation is a
nonzerodivisor on every fiber.
\end{proof}

\subsection{Duality on a relative hyperplane}

\begin{lemma}\label{lem:dualpair}
Let $S$ be a hyperplane section. Stable pairs $\OO_S\to F$ of
degree $d>0$ and Euler characteristic $n$ correspond to nonzero
sections $\OO_S\to E'$ of rank-one torsion-free sheaves with
\[
 \deg E'=d,\qquad \chi(E')=h-n-d.
\]
This is an equivalence on families on flat relative hyperplanes,
with base-flat sheaves and sections nonzero on every geometric fiber.
\end{lemma}
\begin{proof}
Use degrees zero and one for $J=[\OO_S\to F]$. A pure sheaf
of dimension one is Cohen--Macaulay of codimension one on $S$.
Its derived dual is concentrated in degree one and the resulting
Ext sheaf is again pure of dimension one by Cohen--Macaulay
duality. Dualizing the triangle $J\to\OO_S\to F$ gives
$E'=\RD_S(J,\OO_S)$ in degree zero and
\begin{equation}\label{eq:section}
 0\longrightarrow\OO_S\longrightarrow E'
 \longrightarrow\cExt^1_S(F,\OO_S)\longrightarrow0 .
\end{equation}
In codimension one the stable pair is a quotient of a discrete
valuation ring, so its complex is quasi-isomorphic to an ideal
there. Hence $E'$ is free in codimension one. It has depth at
least one at closed points by \eqref{eq:section}, proving
torsion-freeness. Length is preserved by the duality in codimension
one, and $\chi(\cExt^1_S(F,\OO_S))=-\chi(F(1))=-n-d$ by Serre
duality. These give the two numerical identities.

Conversely a nonzero section of $E'$ is injective and its
quotient $G'$ is pure of dimension one by the depth lemma and
$d>0$. Dualizing gives
\[
 0\longrightarrow (E')^\vee\longrightarrow\OO_S
 \longrightarrow\cExt^1_S(G',\OO_S)
 \longrightarrow\cExt^1_S(E',\OO_S)\longrightarrow0 .
\]
The last term is supported in dimension zero. The middle map is
the required pair. Derived biduality over a Gorenstein surface
identifies the two composite constructions, including their maps,
with the identity.

For the relative assertion let $i:S_B\hookrightarrow X_B=X\times B$
be the relative divisor. For a bounded complex $K$ of base-flat
coherent sheaves used above, Cartier duality reads
\begin{equation}\label{eq:relative}
 i_*\RD_{S_B}(K,\OO_{S_B})\simeq
 \RD_{X_B}(i_*K,\OO_{X_B})[1]\otimes\OO_{X_B}(-S_B).
\end{equation}
The right hand side commutes with base change. In fact a base-flat
coherent sheaf on $X_B$ has locally a finite locally free resolution.
Successive kernels in a free resolution are base-flat, and after
three steps are locally free on the fibers since $X$ is smooth.
Local freeness then follows by flatness and the local criterion.
The same perfection assertion holds for the bounded complexes
by truncating term by term. The fiberwise flatness criterion
for perfect complexes now gives a base-flat sheaf whenever the
derived dual on every fiber is concentrated in one fixed degree.
Equivalently one can apply the local criterion successively to
the differentials of a finite free representative. Fiberwise
injectivity of a section between flat sheaves gives a flat
quotient, so the inverse construction also commutes with base
change. Relative biduality follows from \eqref{eq:relative} and
biduality on $X_B$. This argument avoids a flatness assumption on
the image curves of the original pairs.
\end{proof}

\subsection{The isomorphism of moduli schemes}

\begin{proof}[Proof of Theorem~\ref{thm:bundle}]
Write $\cP_{d,j}=P_{-A(d)+j}(X,d)$ and assume $0\le j<T(d)$.
By \eqref{eq:image}, the image curve has genus strictly above
$G(d-1)$. Theorem~\ref{thm:geometry} puts it in a hyperplane
$S$, which is unique by \eqref{eq:two} since $d>\kappa$. Multiplication by the equation of $S$ on $F$ factors through
the finite-length cokernel of the pair, and thus vanishes by
purity. Lemma~\ref{lem:dualpair} gives a sheaf $E'$ on $S$ with
$\chi(E')=M(d)-j$. The twist $E=E'(-k)$ has polynomial
\eqref{eq:poly}. Conversely a nonzero section of $E(k)$ gives a
stable pair with the required invariants.

\paragraph{Recovery from a family of pairs.}
On a fiber there is a triangle
\[
 \OO_X(-1)\longrightarrow I^\bullet=[\OO_X\to F]
 \longrightarrow i_*J\longrightarrow \OO_X(-1)[1],
 \qquad J=[\OO_S\to F].
\]
By Lemma~\ref{lem:dualpair}, $J\simeq\RD_S(E(k),\OO_S)$, hence
$\mathbb H^q(S,J(1))=H^{2-q}(S,E(k))^*$.
Theorem~\ref{thm:vanishing} gives vanishing for $q=0,1$ here.
Twisting the triangle by $H$ yields
\begin{equation}\label{eq:recover}
 \mathbb H^0(X,I^\bullet(1))=\CC,\qquad
 \mathbb H^1(X,I^\bullet(1))=0 .
\end{equation}
The first group maps to the line defining $S$ in
$H^0(X,\OO_X(1))$.

For a family over $B$ apply cohomology and base change to
$\mathbf R p_* I^\bullet(1)$, where $p:X_B\to B$ is the
projection. This is a perfect complex on $B$, with no negative
fiber cohomology. Formula~\eqref{eq:recover} gives a line bundle
in degree zero compatible with base change, and its map to
$H^0(X,\OO_X(1))\otimes\OO_B$ is a subbundle by fiberwise
injectivity. Its equation kills the image of the family section
by the hypercohomology sequence. To see that it kills the whole
sheaf, first work over a local Artin base. The image of
multiplication would be supported on the finite support of the
cokernel. The filtration of the target $F(1)$ by powers of the maximal ideal has
graded pieces that are direct sums of the pure closed fiber by
flatness. Intersecting the image with this filtration would give, if the
image were nonzero, a nonzero finite-length subsheaf of one of
these graded pieces, contradicting purity. Applying
this argument to all infinitesimal neighborhoods and using Krull
intersection proves the assertion for the universal family and
hence after every base change. We obtain a relative hyperplane
and may now apply Lemma~\ref{lem:dualpair} in families.

\paragraph{Descent and the inverse.}
On the scalar $\mathbb G_m$-gerbe of stable sheaves over
$\MM_{r,j}$ the sections of $E(k)$ form a vector bundle of rank
$M(d)-j$ by Theorem~\ref{thm:vanishing} and base change. This
rank is positive by \eqref{eq:tw} and $j<T(d)\le k+2$.
The bundle of lines descends to a Brauer--Severi scheme $T$ over
$\MM_{r,j}$, since local universal families differ by line bundles
from the base and scalar automorphisms act trivially on the
projectivization. Equivalently, one descends the endomorphism
algebra of the section bundle and takes its Brauer--Severi
scheme. This gives an \'etale locally trivial projective space
bundle, smooth and proper over its base.

The preceding construction gives $\cP_{d,j}\to T$.
Conversely, on a chart of $T$ with universal sheaf and
tautological line $\mathcal L$ of sections, replace $E(k)$ by
$E(k)\otimes p^*\mathcal L^{-1}$, using $p$ for the projection to the chart. Evaluation now defines a
section from the structure sheaf on the relative surface given
by Lemma~\ref{lem:sheafbase}. Both the twist and the section are
unchanged by tensoring the universal family with a base line
bundle. Thus Lemma~\ref{lem:dualpair} produces a family of stable
pairs descending to $T$. The relative equation obtained from
\eqref{eq:recover} agrees with the original one, since the latter
already gives a generator on every fiber. Relative biduality
therefore shows that the two morphisms are inverse, including
on nonreduced bases.
\end{proof}

\begin{corollary}\label{cor:PT}
Let $\Omega_{r,j}=\chi(\MM_{r,j},\nu_{\MM_{r,j}})$, where
$\nu$ denotes the intrinsic Behrend function. In the range of
Theorem~\ref{thm:bundle}, the stable pair invariant is
\begin{equation}\label{eq:pt}
 P_{-A(d)+j,d}=(-1)^{M(d)-j-1}(M(d)-j)\Omega_{r,j}.
\end{equation}
At $j=T(d)$ there exist stable pairs outside hyperplanes.
Every such pair at that value is the structure sheaf quotient
of a curve as in \eqref{eq:firstres}.
\end{corollary}
\begin{proof}
Stable pair invariants on a Calabi--Yau threefold are weighted
Euler characteristics by the symmetric obstruction theory of
\cite{PT} and \cite[Theorem~4.18]{Behrend}. Under the smooth
morphism in Theorem~\ref{thm:bundle} the Behrend function
pulls back with the sign of the relative dimension
\cite[Proposition~1.5]{Behrend}. Each fiber has Euler
characteristic $M(d)-j$. This proves \eqref{eq:pt}.
At the endpoint use Proposition~\ref{prop:attain} with $a=1$.
If the pair is outside hyperplanes, so is its image by purity.
The bound $\pa(C)\le G(d-1)$ in \eqref{eq:image} forces the
cokernel to vanish.
\end{proof}

\begin{corollary}\label{cor:deform}
For each fixed multidegree, $\Omega_{r,j}$ is independent of the
smooth member $X$ for every $0\le r<\kappa$ and $j\ge0$.
\end{corollary}
\begin{proof}
Choose $k\ge\max(22,j+2)$ and $d=\kappa k+r$. Then $T(d)>j$,
so \eqref{eq:pt} expresses $\Omega_{r,j}$ as a stable pair invariant
divided by a nonzero signed integer depending only on $d,j$ and
the multidegree. The smooth locus in the parameter space of ordered
equations is connected, and the curve class is determined by its
degree by weak Lefschetz. Deformation invariance of stable pair
invariants \cite{PT} gives the claim.
\end{proof}

\section{Gopakumar--Vafa invariants near the maximal genus}\label{sec:numbers}

\subsection{From stable pairs to a polynomial in the degree}

Let $n_{g,d}$ be the Gopakumar--Vafa invariants defined by the
Gromov--Witten expansion. We use the stable pair variable $y$ with
$-y=\exp(iu)$, where $u$ is the Gromov--Witten variable. Set
\[
 Z=1+\sum_{d>0}\sum_n P_{n,d}y^n Q^d,\qquad
 L_d(y)=[Q^d]\log Z,\qquad
 V_d(y)=\sum_{g\ge0}n_{g,d}\,y^{1-g}(1+y)^{2g-2}.
\]
The Gromov--Witten/stable pairs correspondence for complete
intersections \cite[Corollary~2]{PP} and fixed-class finiteness \cite{DIW}
give the rational function identities, expanded at $y=0$,
\begin{equation}\label{eq:multi}
 L_d(y)=\sum_{l\mid d}\frac1l V_{d/l}((-1)^{l+1}y^l),
 \qquad
 V_d(y)=\sum_{l\mid d}\frac{\mu(l)}l L_{d/l}((-1)^{l+1}y^l).
\end{equation}
The second formula is M\"obius inversion, since the substitutions
compose by multiplying their indices. The degree specifies the curve class, since weak Lefschetz gives
$H_2(X,\ZZ)\simeq H_2(\PP^{c+3},\ZZ)$ via the inclusion.

\begin{lemma}\label{lem:partition}
Assume $d\ge22\kappa$ or $\kappa=5$ and $d\ge20$. In the
expansion of $V_d$, every product in \eqref{eq:multi} from a
nontrivial partition of $d$, including a repeated partition
from a multiple cover, has smallest exponent strictly greater
than $-A(d)+T(d)$.
\end{lemma}
\begin{proof}
For a part of degree $e$, the least possible exponent is bounded
below by minus an upper bound for $\pa(C)-1$ in degree $e$, by
\eqref{eq:image}. Denote the maximum of $\pa(C)-1$ by $B_e$.
We must show $A(d)-\sum_i B_{d_i}>T(d)$ for every nontrivial
partition. On the quintic $B_e=A(e)$ for all $e$.
For the partition $(d-1,1)$ the difference is $T(d)+1$.
For all others subadditivity of $\eps$ bounds it below by
$\sum_{i<l}d_i d_l/5\ge2(d-2)/5>T(d)$. Indeed for two parts
this is immediate, and for three or more the numerator is at
least $2d-3$ by merging parts until three remain.

For $d\ge22\kappa$ we give a direct argument that does not
require the sharp genus bound in the smaller degrees. Choose
pure curves $C_i$ realizing $B_{d_i}$, which exist by
Theorem~\ref{thm:seeds}, Lemma~\ref{lem:coarse} and integrality.
Suppose $\sum_i B_{d_i}\ge A(d-1)$ and put
$m=\lfloor d/(2\kappa)\rfloor$. As in the proof of
Proposition~\ref{prop:geowall}, $A(d-1)>md$. Thus
$\chi(\omega_{C_i}(-m))=B_{d_i}-md_i>0$ for some $i$.
Apply Lemma~\ref{lem:extract} to this $C_i$, keeping the twist
chosen for the total degree $d$. We still have
$\kappa t(m-t)\le d_i\le d$, so $t\le2$.

Let $b$ be the degree extracted from $C_i$, and let $a=d-b$
include the residual of $C_i$ and all the other parts.
Their combined contribution to $\sum B_{d_i}$, including the
twist in \eqref{eq:resgen}, is at most $U(a)+ta$ by
superadditivity of $U$. For an integral divisor of class $2H$
we have $b\ge2\kappa(m-2)>d-6\kappa$. The same estimate
from Lemma~\ref{lem:double} as in Proposition~\ref{prop:geowall}
therefore gives $\sum B_{d_i}<A(d-1)$. Otherwise, using a
hyperplane factor if necessary, we can extract $b>d/2-3\kappa$
on a hyperplane. Now $\sum B_{d_i}\le A(b)+U(a)+a$, so
\eqref{eq:gapcost} excludes $a\ge2$. Finally $a=1$ means that
the residual of $C_i$ is empty and the sole other part is a line.
Hence $\sum B_{d_i}\le A(d-1)-1$, again a contradiction.

A substitution with
$l\ge2$ in \eqref{eq:multi} repeats each part $l$ times for the
exponent estimate and so is covered by the same argument.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gv}]
Theorem~\ref{thm:geometry} and \eqref{eq:image} give
$P_{n,d}=0$ for $n<-A(d)$. Lemma~\ref{lem:partition}
identifies the coefficients of $V_d$ with those of $[Q^d]Z$
through exponent $-A(d)+T(d)$. In the finite genus expansion
of $V_d$ the highest nonzero genus contributes the unique
lowest power of $y$. Thus $n_{g,d}=0$ for $g>G(d)$.
For the quintic this vanishing holds also in smaller degrees,
since subadditivity gives a strictly positive difference for
every nontrivial partition in every degree.

Write $A=A(d)$, $M=M(d)$, $z=y/(1+y)^2$ and
$S_r(y)=\sum_{i\ge0}(-1)^i\Omega_{r,i}y^i$.
By Corollary~\ref{cor:PT}, for $0\le j<T(d)$ we have
\begin{equation}\label{eq:change}
 (1+y)^{2A}\sum_{i=0}^j n_{G(d)-i,d}\,z^i
 \equiv (-1)^{M-1}(M-y\partial_y)S_r(y)\pmod{y^{j+1}} .
\end{equation}
To take the coefficient of $z^j$, use the formal residue with
$dz/z=(1-y)dy/(y(1+y))$. The coefficient is
\[
 (-1)^{M-1}[y^j]\,(1-y)(1+y)^{2j-2A-1}
             (M-y\partial_y)S_r(y).
\]
Replacing $y$ by $-x$ gives \eqref{eq:transform}. This derivation
only uses finitely many coefficients of the primitive series.

On a fixed residue class, $A$ and $M$ are quadratic in $d$ with
leading coefficient $1/(2\kappa)$. For $l\ge0$ the expression
$K_l(N)$ in \eqref{eq:transform} is a polynomial in $N$ of
degree $l$ with leading coefficient $1/l!$ by the binomial
theorem. The term indexed by $i$ contributes degree at most
$2(j-i)+2$. This gives \eqref{eq:leading}. In particular
\begin{equation}\label{eq:top}
 n_{G(d),d}=(-1)^{M(d)-1}M(d)\Omega_{r,0}.
\end{equation}
The remaining nonvanishing assertions follow from the evaluation
below.
\end{proof}

\subsection{Extremal moduli and flags}

The linear series calculation gives a description of the
coefficient $\Omega_{r,0}$ in every residue. For
$0<r\le\kappa/2$, let $\mathcal F_r$ be the flag Hilbert scheme
of curves $R\subset S\subset X$ with $S\in|H|$, $\deg R=r$,
$\pa(R)=G(r)$. Every such curve is pure by
Theorem~\ref{thm:surface}.

\begin{proposition}\label{prop:flags}
One has $\MM_{0,0}\simeq |H|$ and
$\MM_{r,0}\simeq\MM_{\kappa-r,0}$ for $0<r<\kappa$.
For $0<r\le\kappa/2$ the morphism
$\mathcal F_r\to\MM_{r,0}$ given by $\OO_S(R)$ is an
\'etale locally trivial $\PP^{a_r-1}$-bundle. In particular
\[
 \chi(\mathcal F_r,\nu_{\mathcal F_r})
 =(-1)^{a_r-1} a_r\,\Omega_{r,0}.
\]
\end{proposition}
\begin{proof}
Lemma~\ref{lem:sheafbase} supplies the supporting surface in
families. In degree zero the fibers are $\OO_S$ and $H^1(\OO_S)=0$.
Evaluation from the line of sections is an isomorphism on every
fiber, hence an isomorphism of families up to a line from the
base. This proves the first identification. At defect zero
the sheaves are maximal Cohen--Macaulay, so $E\mapsto E^\vee(1)$
commutes with base change by \eqref{eq:relative} and gives the
second identification by biduality.

For $0<r\le\kappa/2$, Theorem~\ref{thm:surface} gives exactly
$a_r$ sections and vanishing of $H^1$. Their projectivization
descends as in the proof of Theorem~\ref{thm:bundle}. A section
corresponds by Lemma~\ref{lem:dualpair} to a surjective pair,
since $\cExt^1_S(E,\OO_S)=0$. It thus gives a curve of Euler
characteristic $h-h_r-r=1-G(r)$. Surjectivity persists in
families by Nakayama, and the quotient sheaf is flat. The inverse
is surface duality applied to the universal quotient. The final
formula follows by smooth pullback of the Behrend function.
\end{proof}

\begin{proposition}\label{prop:constants}
For the five types the following table gives the extremal
degrees for $r=0,\pm1,\pm2$, where the subscripts are taken
modulo $\kappa$. The columns $L_X,Q_X$ refer to lines and plane
conics on a general member.
\begin{center}
\normalfont\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Type&$L_X$&$Q_X$&$\Omega_{0,0}$&$\Omega_{\pm1,0}$&$\Omega_{\pm2,0}$\\
\midrule
$(5)$       &2875&609250&5&8625&$-1218500$\\
$(2,4)$     &1280&92288&$-6$&$-5120$&276864\\
$(3,3)$     &1053&52812&$-6$&$-4212$&158436\\
$(2,2,3)$   &720&22428&7&3600&$-89712$\\
$(2,2,2,2)$ &512&9728&$-8$&$-3072$&48640\\
\bottomrule
\end{tabular}
\end{center}
\end{proposition}
\begin{proof}
In degrees one and two, Proposition~\ref{prop:flags} identifies
the moduli with the flags of lines and plane conics, respectively.
The span calculation after Theorem~\ref{thm:surface} works in
families. Indeed $\II_{R/S}(1)=E^\vee(1)$ has $H^1=0$ by
duality, so its sections lift to a subbundle of ambient linear
forms after adjoining the line defining $S$. The resulting
linear span is compatible with base change. A line in its span
is the whole relative line. A conic in its plane is a relative
Cartier divisor of degree two by the fiberwise Cartier criterion.
This identifies the flag schemes with the usual incidences,
including their infinitesimal structure.

Write $\mathcal U$ for the tautological bundle on a Grassmannian.
Lines in a general $X$ are the zeros of a general section of
$\bigoplus_i\operatorname{Sym}^{a_i}\mathcal U^*$ on
$\operatorname{Gr}(2,h)$. For conics the parameter space is
$\PP(\operatorname{Sym}^2\mathcal U^*)$ over $\operatorname{Gr}(3,h)$,
with the convention of lines and tautological subbundle
$\mathcal L$. For an equation of degree $a$ the restriction bundle
is
\[
 \operatorname{Sym}^a\mathcal U^*
 \big/
 \big(\mathcal L\otimes\operatorname{Sym}^{a-2}\mathcal U^*\big).
\]
In each case the defining polynomials generate every fiber and
the total rank equals the parameter space dimension, respectively
$2(h-2)$ and $3(h-3)+5$. Generic smoothness applied to the
incidence gives reduced finite zeros on a general $X$. The locus
of singular conics is avoided by the same incidence dimension
count. Over the finite sets the choices of hyperplane form
$\PP^{h-3}$ and $\PP^{h-4}$, respectively. Consequently
\[
 \Omega_{0,0}=(-1)^{h-1}h,\quad
 \Omega_{\pm1,0}=(-1)^{h-3}(h-2)L_X,\quad
 \Omega_{\pm2,0}=(-1)^{h-4}(h-3)Q_X .
\]
Corollary~\ref{cor:deform} extends the formulas for $\Omega_{r,0}$
to every smooth member, with $L_X,Q_X$ still denoting the counts
on a general member.

For completeness the two top Chern numbers can be computed as
follows, in agreement with the counts in \cite{Hiep}.
Take $t_i=3^i$, $0\le i<h$, with weights $-t_i$ on $\CC^h$.
For a subset $I$ write $W_a(I)$ for the multiset of sums of
$a$ elements of $(t_i)_{i\in I}$ indexed by monomials,
$W_0(I)=\{0\}$, and put
\[
 D_I=\prod_{i\in I,\,j\notin I}(t_i-t_j),\qquad
 N_I=\prod_{\lambda=1}^c\prod_{w\in W_{a_\lambda}(I)}w .
\]
The fixed point formula \cite{ES} gives
\[
 L_X=\sum_{|I|=2}\frac{N_I}{D_I},\qquad
 Q_X=\sum_{|I|=3}\sum_{q\in W_2(I)}
 \frac{N_I}{D_I\displaystyle\prod_{w\in W_2(I)\setminus\{q\}}(w-q)
 \displaystyle\prod_{\lambda=1}^c\prod_{u\in W_{a_\lambda-2}(I)}(q+u)} .
\]
Here $D_I$ is the tangent Euler class of the Grassmannian,
$w-q$ are the vertical tangent weights and $q+u$ are the
weights removed in the quotient. The accompanying script
\texttt{low\_counts.py} evaluates these sums by rational arithmetic.
\end{proof}

\begin{corollary}\label{cor:density}
Fix one of the residues in Proposition~\ref{prop:constants}.
Let $K\ge22$ and $0\le J\le K-2$ be integers.
Among $K\le k<2K$ at most $(J+1)(J+2)$ pairs $(k,j)$ with
$0\le j\le J$ satisfy $n_{G(\kappa k+r)-j,\,\kappa k+r}=0$.
In particular, for $J=o(\sqrt K)$, all these genera are
simultaneously nonvanishing for a proportion tending to one
of the degrees in the indicated residue.
\end{corollary}
\begin{proof}
For the indicated $k$ we have $T(\kappa k+r)\ge k-1>J$.
At each $j$ the signed invariant is a nonzero polynomial in
$k$ of degree $2j+2$ throughout the interval, by
Theorem~\ref{thm:gv}. Sum the bounds on the numbers of roots
over $0\le j\le J$.
\end{proof}

\appendix
\section{Incidence calculations for the low-degree curves}\label{app:certificate}

\begin{proposition}\label{prop:certificate}
For each type in the table, a general complete intersection of that type in
$\PP^N$, $N=c+3$, contains smooth integral curves of all the indicated
degrees and genera. The curves can be taken from the families described
below. The last column records the ranks in the proof, in the order of
the pairs in the middle column.
\begin{center}
\normalfont\small
\begin{tabular}{@{}lll@{}}
\toprule
Multidegree & $(d,g)$ & Rank modulo the ideal\\
\midrule
$(5)$       & $(1,0),(2,0)$                         & $6,11$\\
$(2,4)$     & $(1,0),(2,0),(3,1),(4,3)$             & $8,14,18,20$\\
$(3,3)$     & $(1,0),(2,0),(3,1),(4,1)$             & $8,14,18,24$\\
$(2,2,3)$   & $(1,0),(2,0),(3,1),(4,1)$             & $10,17,21,28$\\
$(2,2,2,2)$ & $(1,0),(2,0),(3,0),(4,1),(5,1),(6,2)$ & $12,20,28,32,40,44$\\
\bottomrule
\end{tabular}
\end{center}
\end{proposition}

\begin{proof}
In the span $\PP^k$ take the following equations $f_j$ of degrees $b_j$,
with the coefficients of the input forms as independent parameters.
A line has $k=1$ and no equations. For $(2,0),(3,1),(4,3)$ use a plane
curve of degree $d$. For $(4,1)$ take two quadrics in $\PP^3$.
For $(3,0)$ and $(6,2)$ take the maximal minors of a $2\times3$ matrix
of linear forms in $\PP^3$ and $\PP^4$, respectively, adding a quadric
in the latter case. For $(5,1)$ use the five principal Pfaffians of
size four of an alternating $5\times5$ matrix of linear forms in $\PP^4$.

For general parameters the minors cut out linear sections of the Segre
threefold $\PP^1\times\PP^2\subset\PP^5$, giving a twisted cubic or a
smooth cubic scroll. On the scroll a quadric section has degree six
and genus two by adjunction. The Pfaffians cut out a linear section
of $\operatorname{Gr}(2,5)\subset\PP^9$, of degree five and trivial
canonical bundle since the Grassmannian has index five. Bertini and
adjunction therefore give a nonempty open set of smooth integral curves
of the required degree and genus in each parameter space.

Write the coordinates as $x_0,\ldots,x_k,y_1,\ldots,y_{N-k}$.
For multidegree $(a_1,\ldots,a_c)$ consider the polynomial map to
ordered defining equations
\[
 F_i=\sum_j G_{ij}(x,y) f_j(x)
       +\sum_{\ell=1}^{N-k}(y_\ell-L_\ell(x))H_{i\ell}(x,y),
 \qquad 1\le i\le c.
\]
The $L_\ell$ are arbitrary linear forms. The multipliers $G_{ij},H_{i\ell}$
are free forms of degrees $a_i-b_j,a_i-1$, respectively, with a negative
degree denoting the zero space. Every $F_i$ vanishes on the curve in the graph of $L$.

At $L=0$ take multipliers depending only on $x$. Their variations in
the full parameter space span the ideal $(f_j,y_\ell)$ in each target
degree. It remains to span $\bigoplus_i (A/I)_{a_i}$, where
$A=\CC[x_0,\ldots,x_k]$ and $I=(f_j)$. Up to signs, the remaining
columns are
\[
 \left(\sum_j G_{ij}\frac{\partial f_j}{\partial u}\right)_{i=1}^c,
 \qquad
 \left(x_vH_{i\ell}\right)_{i=1}^c
 \quad(0\le v\le k,\ 1\le\ell\le N-k),
\]
with $u$ running through the input coefficients of the curve.
A full differential modulo a prime gives a nonzero maximal minor
over $\mathbb Q$ by lifting the parameters to integers. Thus the map
over $\CC$ is dominant. This argument only requires the differential
to be surjective at the test point. Dominance persists on the nonempty
open set of good curve parameters by irreducibility, and the image
contains a dense open set by constructibility.

Here are the complete data for the rank calculation over $\mathbb F_{101}$.
Restart at $s_0=2$ for each of the twenty cases and use coefficients
$c_1,c_2,\ldots$ given by
\[
 s_{m+1}=48271s_m\bmod(2^{31}-1),\qquad
 c_{m+1}=s_{m+1}\bmod101.
\]
Use descending lexicographic order of exponent vectors in
$x_0,\ldots,x_k$. Fill the input forms first, taking the rectangular
matrix in row order before any extra quadric, and the strict upper
triangle of the alternating matrix in lexicographic order of index
pairs. Order the minors by column pairs and the Pfaffians by deleted
index, using the sign convention $M_{ij}M_{kl}-M_{ik}M_{jl}+M_{il}M_{jk}$
for $i<j<k<l$. Fill all $G_{ij}$ and then all $H_{i\ell}$ in row order.
A negative degree consumes no coefficient and degree zero consumes one.

In $\bigoplus_i A_{a_i}$ over the prime field, first insert the columns
$x^\alpha f_j$ in block $i$ for $|\alpha|=a_i-b_j$, with other blocks
zero. Next insert the two groups of derivative columns above. For each
$u$, compute the derivative by incrementing $u$ by one and subtracting
the original equations, since every generator is affine in each input
coefficient separately. For each column subtract previously normalized
pivots until the column vanishes or its first nonzero entry is in a new
row, in which case normalize and retain it. The first step leaves
$d a_i+1-g$ rows without pivots in block $i$. The second step adds
the numbers of pivots in the table, in every case $\sum_i(d a_i+1-g)$.
This proves surjectivity. For lines the entire quotient map comes
from moving the span and is an isomorphism, since its source and target
both have dimension $2(N-1)$. The accompanying script
\texttt{check\_incidence.py} performs these operations using only
integer arithmetic.
\end{proof}

\section*{Computational material}
The supplementary files \texttt{check\_incidence.py} and
\texttt{low\_counts.py} reproduce the ranks in
Proposition~\ref{prop:certificate} and the counts in
Proposition~\ref{prop:constants}, respectively. Both run with
Python 3.9 or later and use only the standard library.

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, implementation of the verification scripts, and
revision of the exposition. The author takes responsibility for
the mathematical statements, proofs, references and accompanying code.

\Needspace{11\baselineskip}
\end{document}